\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\DeclareMathSizes{10}{10}{7}{6}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Monotone Sections and an Entropy Formula for 2-Comparable Triples},pdfauthor={Shuma Sato}}
\allowdisplaybreaks[2]
\title{Monotone Sections and an Entropy Formula\\for 2-Comparable Triples}
\author{Shuma Sato}
\date{December 5, 2026}
\begin{document}
\maketitle

\begin{abstract}

Let \(G(n)\) be the largest size of a set in \([n]^3\) in which one of any two distinct triples is strictly larger in at least two coordinates. We express its growth exponent \(\rho_3\) as a variational ratio of joint entropy to the information needed to describe three monotone sections. A random chain construction turns these information costs into packing volumes. The variational problem on two levels has value \(3/2\), and every finite 2-comparable point support has weighted exponent strictly below \(\rho_3\). A median cut gives \(G(n)\le n^{1.98}\). Exact certificates for a six-interval upper bound and an explicit packing give \(1.56<\rho_3<1.89\). The packing also gives a lower bound with one coefficient valid at every side length.


\end{abstract}
\section{Introduction}

Write \([n]=\{1,\ldots,n\}\). Two triples are \emph{2-comparable} if one is strictly larger than the other in at least two coordinates. Let \(M(a,b,c)\) be the largest size of a pairwise 2-comparable subset of \([a]\times[b]\times[c]\), and put \(G(n)=M(n,n,n)\). A set is pairwise 2-comparable exactly when each fixed-coordinate section is a strictly increasing chain on the other two axes. The sections settle every pair with a common coordinate. A pair differing in all three coordinates always has two strict comparisons in the same direction. In particular each two-coordinate projection is injective.

Gowers and Long [2, Problem 1.9] asked for the growth of \(G\). This is also the aligned-tripod packing problem, with the triples serving as apices [1, \S{}1.2]. Tiskin's work on tripods gives the qualitative bound \(G(n)=o(n^2)\) [8]. Green [3, Problem 88] asked whether there is a fixed power saving from \(n^2\). The companion paper [4] gave such a saving and showed that the optimal exponent for color-avoiding paths in general three-colored tournaments is \(1/\rho_3\), where \(\rho_3=\lim_{n\to\infty}\log G(n)/\log n\). To describe \(\rho_3\) itself, we quantify how much information a coordinate must carry about its section.

Let \(B\) have law \(P\) on \([q]^3\), and write \(B_{-i}\) for the pair of coordinates other than \(i\). A strict chain in \([q]^2\) increases strictly in both coordinates. For each \(i\), encode the section containing \(B\) by \(T_i=(B_i,\Gamma_i)\), where \(\Gamma_i\) is a random strict chain containing \(B_{-i}\) almost surely. Let \(\mathcal I_q(P)\) be the minimum of \(\sum_i I(B;T_i)\) over these chain choices. Entropies and mutual informations use natural logarithms.

\textbf{Theorem 1 (Entropy formula).} The variational supremum below equals \(\rho_3\). Its restriction to \(q=2\) is \(3/2\).
\begin{equation*}
\boxed{\displaystyle
\rho_3=\sup_{\substack{q\ge2,\ P\text{ on }[q]^3\\ H(B)>0}}
  \frac{3H(B)}{\mathcal I_q(P)} .} \tag{1}
\end{equation*}

Splitting coarse coordinates into symbols \((b,\Gamma)\) creates a product for each occupied cell. Two cells sharing a symbol have their other coordinates ordered by its chain. With optimal chain weights the mean negative log-volume equals \(\mathcal I_q(P)\). For the upper bounds we coarsen a comparable grid into intervals. The sections project to weakly increasing paths, which we test by their probabilities and covariances.

\textbf{Theorem 2 (Quantitative bounds).} Put \(d_{\rm up}=377177277/200000000=1.885886385\). For every pairwise 2-comparable set \(S\) and any probability weights \(u_i\) on its three coordinate alphabets,

\begin{equation*}
\sum_{x\in S}\prod_{i=1}^3 u_i(x_i)^{d_{\rm up}/3}\le 1. \tag{2}
\end{equation*}

In particular \(M(a,b,c)\le(abc)^{125725759/200000000}\). There is an admissible family of ordered products with critical exponent \(d_*\) satisfying

\begin{equation*}
1.56004835494<d_*<1.560048354944,
\qquad
e^{-42}n^{d_*}\le G(n)\le n^{d_{\rm up}}\quad(n\ge1).
\tag{3}
\end{equation*}

Consequently \(1.56004835494<\rho_3\le1.885886385\).

Section 2 proves the formula, derives the weighted inequality, and shows why finite point supports only approach \(\rho_3\). Section 3 gets the median bound from covariances and (2) from six intervals. Section 4 iterates \(4{,}757{,}344\) products and stops near a prescribed scale to give (3) for every \(n\). These bounds sharpen the power saving and the construction with exponent greater than \(1.558737\) in [4]. The appendices give the arithmetic checks.

\section{The variational principle}

\subsection{Lexicographic growth and ordered products}

The lexicographic product of two 2-comparable sets is comparable. For two different words of triples, the first differing letter supplies two strict comparisons that persist in the corresponding coordinate words. In particular \(G(ab)\ge G(a)G(b)\). For any fixed \(a\ge2\) and \(a^k\le n<a^{k+1}\), monotonicity gives \(\log G(n)/\log n\ge k\log G(a)/((k+1)\log a)\). It follows that

\begin{equation*}
\rho_3=\lim_{n\to\infty}\frac{\log G(n)}{\log n}
      =\sup_{a\ge2}\frac{\log G(a)}{\log a}. \tag{4}
\end{equation*}

For each label \(e\) of a finite family let \(R_e=A_{1e}\times A_{2e}\times A_{3e}\), where each \(A_{ie}\) is a nonempty set of symbols in its ordered coordinate alphabet. The family is \emph{admissible} if every pair of points chosen from different products is 2-comparable. Products with disjoint symbol sets on all axes satisfy this condition because all three comparisons are strict. For products sharing a symbol on axis \(i\), admissibility is equivalent to strict separation in the same direction on both remaining axes. Indeed, two points can use the common symbol and choose their other coordinates independently. This pair test applies to arbitrary sets of symbols on each side.

Give each axis a probability distribution with positive masses and let \(a_{ie}\) be the mass of \(A_{ie}\). Put \(V_e=\prod_i a_{ie}\). For a family with at least two labels, \(0<V_e<1\). Its \emph{critical exponent} \(d\) is the unique positive solution of \(Q(d)=1\), where \(Q(s)=\sum_e V_e^{s/3}\).

\textbf{Lemma 3 (From products to grids).} The critical exponent of an admissible family as above is at most \(\rho_3\). Every probability law \(P\) on its labels gives the bound
\begin{equation*}
\rho_3\ge \frac{3H(P)}{\sum_e P(e)\log(1/V_e)}. \tag{5}
\end{equation*}

\emph{Proof.} Represent symbols by intervals of their masses, in symbol order. A side is now a union of intervals. Map \((0,1)\) onto each side in increasing order, scaling Lebesgue measure by the side mass and omitting cut points. This places a scaled copy of the family in each product. Leaves compare at their first differing label, so each node may permute the axes. For cuboids this is the iteration of Gowers and Long [2, Lemma 3.3].

Take \(P\) rational and use words of length \(k\) with \(kP(e)\) occurrences of label \(e\). Concatenate three such words with the three cyclic axis permutations. Every axis then plays each role once, so all \((k!/\prod_e(kP(e))!)^3\) leaves have mass \(\ell_k=\prod_e V_e^{kP(e)}\) on each axis.

Sample \(n=\lceil\ell_k^{-1}\rceil\) independent uniform coordinates per axis. Each leaf is hit on all three axes with probability at least \((1-e^{-1})^3\). Choose a point from each hit leaf and rank the sampled coordinates. Stirling's formula and (4), applied to a sample hitting at least the expected number of leaves, give (5). Approximation covers real \(P\). At the root, \(P(e)=V_e^{d/3}\) makes the ratio in (5) equal to \(d\).

\subsection{From chain information to ordered products}

Let \(Y\) have law \(\nu\) on \([q]^2\). A probability law on strict chains gives a coverage vector \(c\), where \(c_s\) is the probability of containing \(s\). The possible vectors form the convex hull \(\mathcal C_q\) of the chain indicators, including the empty chain. We have
\begin{equation*}
\min_{\Gamma:\,\Pr(Y\in\Gamma)=1} I(Y;\Gamma)
 =\min_{c\in\mathcal C_q}\sum_{s:\,\nu(s)>0}\nu(s)\log\frac1{c_s}
 =:J_q(\nu). \tag{6}
\end{equation*}

To see this, minimize the mean relative entropy of the conditional chain law given \(Y\) against a reference law \(\lambda\). For a fixed conditional law the best \(\lambda\) is its chain marginal, giving \(I(Y;\Gamma)\). For a fixed \(\lambda\) the best law given \(Y=s\) is \(\lambda\) conditioned on containing \(s\), with relative entropy \(\log(1/c_s)\). A zero \(c_s\) at a positive-mass cell gives infinite cost. Minimizing in either order proves (6). This is the graph entropy of the incomparability graph [5]. It vanishes exactly when one chain covers the support.

Write \(P_{-i\mid b}\) for the conditional law of \(B_{-i}\) given \(B_i=b\). By the chain rule, (6) gives the section costs in (1) as
\begin{equation*}
\mathcal I_q(P)=\sum_i\left[H(B_i)+
  \sum_{b:\,P_i(b)>0}P_i(b)\,J_q(P_{-i\mid b})\right].
\end{equation*}

For each \(i,b\) of positive mass choose a chain law \(\lambda_{i,b}\) attaining the minimum, with coverage vector \(c_{i,b}\). The minimum exists by compactness and lower semicontinuity, with finite cost possible by singleton chains. Give the refined symbol \((b,C)\) mass \(P_i(b)\lambda_{i,b}(C)\), retaining positive weights. Order these symbols by \(b\) with arbitrary order within each \(b\). For \(e\) in the support of \(P\), take the product whose \(i\)th side consists of the symbols \((e_i,C)\) for which \(C\) contains \(e_{-i}\). Sharing a symbol forces the remaining two sides to be strictly separated in the same direction, so the products are admissible. Their volumes satisfy

\begin{equation*}
V_e=\prod_{i=1}^3 P_i(e_i)\,c_{i,e_i}(e_{-i}).
\end{equation*}

In particular \(\mathbb E_P[-\log V_B]=\mathcal I_q(P)\). Lemma 3 bounds the ratio in (1) by \(\rho_3\). For the reverse inequality take \(P\) uniform on a largest comparable set in \([q]^3\). Each section lies on a chain, so \(\mathcal I_q(P)=\sum_i H(B_i)\le3\log q\), whereas \(H(B)=\log G(q)\). Now use (4).

\subsection{Computing the chain cost}

For example, take the uniform law on \(s_0=(1,1)\), \(s_1=(2,3)\), and \(s_2=(3,2)\). The cell \(s_0\) can share a chain with either of the other cells, which are incomparable.

\begin{equation*}
\begin{array}{ccc}
\cdot & s_1 & \cdot\\
\cdot & \cdot & s_2\\
s_0 & \cdot & \cdot
\end{array}
\qquad
\{s_0,s_1\},\quad \{s_0,s_2\}.
\end{equation*}

Choose these two chains with probability \(1/2\) each. The coverages are \(1,1/2,1/2\), so the cost is \((2/3)\log2\). This is optimal since \(c_{s_0}\le1\) and \(c_{s_1}+c_{s_2}\le1\) give \(c_{s_0}c_{s_1}c_{s_2}\le1/4\). A fixed assignment of cells to chains has minimum label entropy \(H(2/3,1/3)\), which is larger. The common cell can use either of the two refined symbols, while each incomparable cell requires its own.

In general the coverage vectors are given by the antichain inequalities

\begin{equation*}
\mathcal C_q=\left\{c\ge0:\ \sum_{s\in A}c_s\le1
                          \text{ for every antichain }A\right\}. \tag{7}
\end{equation*}

Every chain meets an antichain at most once. Conversely, for a rational feasible vector \(c_s=m_s/L\), replace each cell \(s\) by \(m_s\) incomparable copies and keep the order between different cells. An antichain of copies has size at most \(L\) by (7). Dilworth's theorem [6] partitions the copies into at most \(L\) chains. Pad with empty chains to make \(L\) and choose one uniformly. Projection gives the coverages \(m_s/L\). Rational approximation gives the real case, so (6) and (7) express \(J_q\) as a finite convex minimization.

\subsection{The exact value on two levels}

On \(\{0,1\}^2\) the maximal strict chains \(\{00,11\}\), \(\{01\}\) and \(\{10\}\) partition the square. Enlarging each chain to its unique maximal chain can only lower the information cost. The enlarged chain is determined by \(B_{-i}\), so \(\mathcal I_2(P)=\sum_i H(T_i)\) for the resulting deterministic encodings.

Let \(\Pi\) be the parity of \(B_1+B_2+B_3\). Encode the minority position by indicators \(L_1,L_2,L_3\), all zero when the bits agree. The pair \((\Pi,L)\) determines \(B\). The two-point chain in \(T_i\) identifies \(B_i=\Pi\) and allows either three equal bits or a minority at \(i\). Each singleton chain identifies all of \(B\). Thus \(T_i\) records exactly \((\Pi,L_{-i})\). The chain rule gives
\begin{equation*}
\mathcal I_2(P)=3H(\Pi)+\sum_i H(L_{-i}\mid \Pi)
  \ \ge\ 3H(\Pi)+2H(L\mid\Pi)\ \ge\ 2H(B).
\end{equation*}
Expand each \(H(L_{-i}\mid\Pi)\) in coordinate order and condition on all earlier coordinates to count each term of \(H(L\mid\Pi)\) twice. Equality holds for the uniform law on \(\{000,011\}\), with \(H(T_1)=0\) and \(H(T_2)=H(T_3)=\log 2\).

\subsection{Comparable supports and the weighted inequality}

Restricting to laws supported on actual comparable sets yields the equivalent formula

\begin{equation*}
\rho_3=\sup_{\substack{P\ {\rm on\ a\ finite\ comparable\ set}\\ H(P)>0}}
                  \frac{3H(P)}{\sum_i H(P_i)}. \tag{8}
\end{equation*}

The section costs vanish, and uniform laws on largest sets in cubes approach the supremum by (4). For a fixed support \(S\), probability weights \(u_i\), and \(\theta=d/3>0\), write \(K(u)=\sum_{x\in S}\prod_i u_i(x_i)^\theta\). Then

\begin{equation*}
\max_u\log K(u)
=\max_{P\ {\rm on}\ S}\left(H(P)-\theta\sum_i H(P_i)\right). \tag{9}
\end{equation*}

Maximize \(H(P)+\theta\sum_i\mathbb E_P\log u_i(X_i)\) in either order. For fixed \(u\) with \(K(u)>0\) the unique maximizing law is \(P_u(x)=K(u)^{-1}\prod_i u_i(x_i)^\theta\), with value \(\log K(u)\). For fixed \(P\) the relative entropy inequality gives the unique weights \(u_i=P_i\). Thus (9) is the finite entropy and Brascamp--Lieb duality [7], and its optimizers satisfy both conditions. By (8), the least \(d\) with \(K(u)\le1\) for every comparable support and all weights is \(\rho_3\).

\textbf{A five-point calculation.} In the Gowers--Long example [2, \S{}3.3], take the uniform law on \(000,012,120,201,222\), using levels \(0,1,2\). Each marginal has frequencies \(2,1,2\) out of five. Substitution in (8) gives

\begin{equation*}
\rho_3\ge \frac{5\log5}{5\log5-4\log2}>\frac32,
\qquad\text{since } 5^5<2^{12}.
\end{equation*}

\subsection{Finite point supports give strict lower bounds}

\textbf{Theorem 4 (Finite nonattainment).} For a finite 2-comparable set \(S\) with at least two points, define its weighted exponent by

\begin{equation*}
d(S)=\sup_{\substack{P\ {\rm on}\ S\\H(P)>0}}
       \frac{3H(P)}{\sum_i H(P_i)}.
\end{equation*}

Then \(d(S)<\rho_3\). In particular \(G(n)<n^{\rho_3}\) for every \(n\ge2\).

\emph{Proof.} The five-point calculation gives \(\rho_3>3/2\), so assume \(d(S)>3/2\). The two-coordinate projections are injective, so \(d(S)\le2\). Near a point mass \(e_0\), put \(\varepsilon=1-P(e_0)\) and let \(\varepsilon_i\) be the probability of differing on axis \(i\). Then \(\varepsilon_i\le\varepsilon\) and \(\sum_i\varepsilon_i\ge2\varepsilon\). Each \(H(P_i)\) is at least \(\varepsilon_i\log(1/\varepsilon)\), while \(H(P)=\varepsilon\log(1/\varepsilon)+O(\varepsilon)\). The ratio thus has upper limit at most \(3/2\) at each point mass, and compactness gives a maximizing law \(P\) of positive entropy.

On the positive support of \(P\), (9) at \(\theta=d(S)/3\) gives
\begin{equation*}
K(P_1,P_2,P_3)=1,\qquad P(e)=V_e^\theta,\qquad V_e=\prod_i P_i(e_i).
\end{equation*}

If two symbols of \(e\) were unique to \(e\), then \(P(e)\le P(e)^{2\theta}<P(e)\). Thus at least two sections through each point contain another point.

\textbf{The gain from one symbol.} Regard the points as products of single symbols with weights \(P_i\). Their power sum is one. Suppose an admissible product can use one new symbol and sides of masses with product \(w>0\) on the other axes. Give the new symbol unnormalized mass \(t=w^{\theta/(1-\theta)}\), so the added volume contributes \((tw)^\theta=t\). Normalizing its axis divides the power sum by \((1+t)^\theta\). The new sum is \((1+t)^{1-\theta}>1\), so the critical exponent increases. It remains to make room for such a product.

\textbf{The corners of the support.} If two coordinate maxima never occur together, combine them with a new maximum on the remaining axis. Each old point is strictly smaller in the new axis and at least one of the other two. A missing pair of minima works by reversal. Otherwise there are points \(F\) at all three maxima and \(O\) at all three minima. On a section at one maximum the other two attain their maxima together by monotonicity, and the minima follow by reversal.

Choose two nontrivial sections through \(F=(x_+,y_+,z_+)\) and call their fixed axes \(x,y\). Their predecessors of \(F\) have distinct \(z\) coordinates because they are oppositely ordered on \(x,y\). Name the axes so that the predecessor \(E\) on \(x=x_+\) is higher in \(z\). The triple \((x_+,y_+,z_E)\) compares with every point except \(E,F\). On the top \(x\) and \(y\) sections the remaining points are lower in \(z\) and in the unfixed coordinate of \(x,y\). On \(z=z_E\) they are lower in \(x,y\) by monotonicity and the maximality of \(x_E\). Every other point differs in all three coordinates.

\textbf{Making room in the two sections.} Represent the symbols by intervals of lengths \(P_i\). The last points of two nontrivial sections through \(O\) have disjoint intervals on the remaining axis, by the same opposite-order argument. At least one of those intervals lies wholly in one half. Say it belongs to \((u_{\min},v_0,w_0)\). If the interval lies in the lower half, so does the entire \(u=u_{\min}\) section. If it lies in the upper half, the \(v=v_0\) section starts at this point and lies in the upper half. By permuting axes and reversing them together we can prescribe the fixed axis, the halved axis, and the half.

Replace \(E,F\) by scaled copies of the configuration, preserving their contributions to the power sum. In \(E\) place a section with fixed \(z\) interval \(Z\) in the left half of the parent \(x\) interval. In \(F\) place a section with fixed \(y\) interval \(Y\) in its right half. Both parents share the \(x_+\) interval. Subdivide all axes at the interval endpoints and at this midpoint on \(x\), retaining each side as a union of symbols. Insert the new symbol \(x_{\rm new}\) at the midpoint, as in \hyperref[fig-theorem4-insertion]{Figure 1}.

\begin{figure}[!htbp]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\begin{picture}(446,112)
  \put(268,104){\makebox(0,0){\small Shared \(x_+\) interval}}
  \linethickness{0.55pt}
  \put(112,91){\color[HTML]{58616C}\line(1,0){312}}
  \put(112,87){\color[HTML]{58616C}\line(0,1){8}}
  \put(424,87){\color[HTML]{58616C}\line(0,1){8}}

  \put(112,61){\color[HTML]{F3F5F6}\rule{312pt}{17pt}}
  \put(112,32){\color[HTML]{F3F5F6}\rule{312pt}{17pt}}
  \put(112,61){\color[HTML]{B8C1C9}\framebox(312,17){}}
  \put(112,32){\color[HTML]{B8C1C9}\framebox(312,17){}}

  \put(121,63){\color[HTML]{CFE6F2}\rule{129pt}{13pt}}
  \put(287,34){\color[HTML]{D5EBDD}\rule{129pt}{13pt}}
  \put(121,63){\color[HTML]{547E95}\framebox(129,13){}}
  \put(287,34){\color[HTML]{5B8069}\framebox(129,13){}}
  \put(185.5,69){\makebox(0,0){\small Children meeting \(Z\)}}
  \put(351.5,40){\makebox(0,0){\small Children meeting \(Y\)}}
  \put(0,69){\makebox(102,0)[r]{\small Copy in \(E\)}}
  \put(0,40){\makebox(102,0)[r]{\small Copy in \(F\)}}

  \put(112,19){\color[HTML]{58616C}\vector(1,0){319}}
  \put(439,19){\makebox(0,0){\small \(x\)}}
  {\color[HTML]{9C3B2E}
   \linethickness{0.8pt}
   \multiput(268,22)(0,5.5){12}{\line(0,1){3}}
   \put(268,19){\circle*{3}}
   \put(268,7){\makebox(0,0){\small \(x_{\rm new}\)}}}
\end{picture}
\endgroup
\caption{Inserting \(\{x_{\rm new}\}\times Y\times Z\), seen along the shared \(x_+\) interval. Children of \(E\) that meet \(Z\) lie to the left of \(x_{\rm new}\) and have \(y<Y\). Children of \(F\) that meet \(Y\) lie to the right and have \(z>Z\).}
\label{fig-theorem4-insertion}
\end{figure}

Add \(\{x_{\rm new}\}\times Y\times Z\). Its coarse triple handles the other parents. A child of \(E\) has \(y<Y\), and if it meets \(Z\) it also has \(x<x_{\rm new}\). A child of \(F\) has \(z>Z\), and if it meets \(Y\) it also has \(x>x_{\rm new}\). Without a shared symbol all three comparisons are strict. The gain from the new symbol and Lemma 3 give \(\rho_3>d(S)\). For a largest set \(S\) in \([n]^3\), its uniform law gives \(\log G(n)/\log n\le d(S)\).

\textbf{Corollary 5 (Finite template families).} Let \(\mathcal F\) be a finite family of nonempty 2-comparable point sets containing a set of at least two points. Set \(D=\max_{S\in\mathcal F}d(S)\), taking \(d(S)=0\) on a singleton. At each node of a recursive construction, partition each side into consecutive pieces in the coordinate order of a template from \(\mathcal F\). Make one child product for each template point. The templates, partitions, axis permutations, and stopping depths may vary across the nodes. With at most one point from each leaf, the supremal growth exponent is \(D<\rho_3\).

\emph{Proof.} Normalize the coordinate weights within each parent. By (9), the sum of the children's volumes to the power \(D/3\) is at most the parent's volume to the same power. Iterating gives a sum at most one over the leaves. On \([n]^3\) with uniform weights, a nonempty leaf has volume at least \(n^{-3}\), so there are at most \(n^D\) points. Conversely, choose a template of exponent \(D\) and positive laws with entropy ratios approaching \(D\). With their marginals as the coordinate weights, Lemma 3 uses that template alone, with cyclic permutations, to approach \(D\). Theorem 4 gives \(D<\rho_3\).

\section{Upper bounds from monotone sections}

\subsection{The law of the section paths}

To prove the weighted bound, we turn a violation into a probability law on a finite set of section paths. The path constraints encode comparability, and a product inequality controls dependence between the three paths.

Fix \(3/2<d<2\), \(\theta=d/3\), \(p=1/\theta\), and \(r=p-1\). A violation gives maximizing weights \(u\) with \(K(u)>1\). By (9) their Gibbs law \(\mu\) has marginals \(u_i\). For nonnegative \(f_i\) of positive norm, replace \(u_i\) by \(u_i f_i^p/\mathbb E_\mu f_i(X_i)^p\).

The new power sum is at most \(K(u)\). Expanding with \(p\theta=1\) gives
\begin{equation*}
\mathbb E_\mu\prod_i f_i(X_i)
\le\prod_i\|f_i(X_i)\|_p
\qquad(f_i\ge0). \tag{10}
\end{equation*}

When a norm is zero, both sides vanish. If some marginal were a point mass, \(\mu\) would lie in a single section, where each of the two other coordinates determines the point. Then (9) would give \(\log K(u)=(1-2\theta)H(\mu)\le0\). Thus the largest marginal atom \(m\) is less than one.

To prescribe interval masses, take words of \(h\) independent draws in lexicographic order. Their support is comparable and (10) tensorizes by conditioning on the last draw. The largest marginal atom is at most \(m^h\). Given positive target masses \(w=(w_0,\ldots,w_{q-1})\) summing to one, cut each axis into consecutive intervals so that each cumulative mass is within \(m^h\) of its target.

For a fixed value of the \(i\)th coordinate word, the other two form a strict chain. The corresponding interval pairs form a weak chain, which lies on a path from \((0,0)\) to \((q-1,q-1)\) with steps \((1,0)\) and \((0,1)\). Choose one such path for each word. A state \(T_i=(b_i,P_i)\) records its interval index and its path, with the other two axes in cyclic order.

Let \(\mathcal A\) consist of the state triples with \((b_{i+1},b_{i+2})\in P_i\) for every \(i\), with indices modulo three. The laws of \((T_1,T_2,T_3)\) are supported on \(\mathcal A\), and (10) applies to functions of the states since each state depends on its coordinate word alone. A subsequential limit keeps (10) and has interval marginals exactly \(w\).

Center real functions \(g_i\) of the states and apply (10) to \(1+tg_i\) for small \(t\). The quadratic coefficient of \(\|1+tg_i\|_p\) is \(r\mathbb E g_i^2/2\). Comparing coefficients gives the variance inequality, which is unchanged by centering.

\begin{equation*}
\operatorname{Var}\!\left(\sum_i g_i\right)
  \le p\sum_i\operatorname{Var}(g_i). \tag{11}
\end{equation*}

\subsection{The median bound}

\textbf{Proposition 6.} For every comparable set \(S\) and any probability weights \(u_i\) on its coordinate alphabets,

\begin{equation*}
\sum_{x\in S}\prod_{i=1}^3 u_i(x_i)^{33/50}\le1.
\end{equation*}

In particular \(M(a,b,c)\le(abc)^{33/50}\) and \(G(n)\le n^{99/50}\) for every \(n\ge1\).

\emph{Proof.} Set \(d=99/50\), so \(r=17/33\). A violation gives the law from Section 3.1 with two intervals of mass \(1/2\). Write the interval sign on axis \(i\) as \(B_i\in\{-1,1\}\). Its path in the two-by-two square passes through exactly one of \((1,-1)\) and \((-1,1)\) in sign coordinates. Let \(O_i\in\{-1,1\}\) be the sign of the first entry of that pair. Thus \(T_i\) is specified by \((B_i,O_i)\) and

\begin{equation*}
O_i(B_{i+1}-B_{i+2})=|B_{i+1}-B_{i+2}|=1-B_{i+1}B_{i+2}.
\end{equation*}

For interval signs \((+,+,-)\) we must have \(O_1=+\) and \(O_2=-\). Every mixed triple is a cyclic shift or sign reversal of this case. Thus all three orientations can agree only when all three interval signs agree. The displayed identity forces a difference between the mixed covariances in (11), and the restriction on agreement limits the probability of a common state in (10).

\textbf{A covariance constraint.} Write \(C=\tfrac13\sum_i\mathbb E B_i B_{i+1}\), \(D=\tfrac13\sum_i\operatorname{Cov}(O_i,O_{i+1})\), and \(V=\tfrac13\sum_i\operatorname{Var}(O_i)\). Also put \(F=\tfrac13\sum_i\mathbb E B_iO_i\), \(U=\tfrac16\sum_{i\ne j}\mathbb E B_iO_j\), and \(h=(1-C)/2\).

Taking linear combinations of \(B_i,O_i\) in (11) gives a positive semidefinite block matrix. Its cyclic average has diagonal block \(r\left(\begin{smallmatrix}1&F\\F&V\end{smallmatrix}\right)\) and forward block \(-\left(\begin{smallmatrix}C&U-h\\U+h&D\end{smallmatrix}\right)\). The difference of the mixed entries follows from the orientation identity. The reverse block is the transpose.

Let \(\omega=\exp(2\pi\mathrm i/3)\). The vectors \((v,v,v)\) and \((v,\omega v,\omega^2v)\), with \(v\in\mathbb C^2\), test the constant and oscillating cyclic modes. In the second mode the mixed-covariance difference becomes the imaginary part of the off-diagonal entry, so its size is constrained by the determinant. Dividing the restricted forms by three gives
\begin{equation*}
A_0=\begin{pmatrix}r-2C&rF-2U\\rF-2U&rV-2D\end{pmatrix},\qquad
A_1=\begin{pmatrix}
r+C&rF+U+\mathrm i\sqrt3\,h\\
rF+U-\mathrm i\sqrt3\,h&rV+D
\end{pmatrix}.
\end{equation*}

The diagonal of \(A_0\) gives \(C\le r/2\) and \(D\le rV/2\). If \(C\le0\), then \(h\ge1/2\), and the determinant of \(A_1\) gives
\begin{equation*}
3/4\le 3h^2\le(r+C)(rV+D)\le 3r^2V/2\le 3r^2/2<3/4.
\end{equation*}
Here \(r+C\) and \(rV+D\) are nonnegative. Thus \(C>0\). The average \((\det A_0+2\det A_1)/3\) cancels the terms linear in \(r\), giving a lower bound on \(D\) through

\begin{equation*}
r^2(V-F^2)+2CD\ \ge\ 2U^2+2h^2\ \ge\ (1-C)^2/2.
\end{equation*}

\textbf{An agreement bound.} Let \(u\) be the probability that all three orientations agree. The sum \(\sum_i O_i O_{i+1}\) is \(3\) on this event and \(-1\) otherwise, so \(D=(4u-1)/3-e_\times\), where \(e_\times=\tfrac13\sum_i e_i e_{i+1}\) and \(e_i=\mathbb E O_i\). The agreement rule lets us bound \(u\) by testing the four possible common states in (10).

Put \(f_i=\mathbb E B_iO_i\) and \(f_\times=\tfrac13\sum_i f_i f_{i+1}\). Squaring \(\sum_i e_i\) gives \(e_\times\ge-(1-V)/2\), and summing squared differences of the \(f_i\) gives \(f_\times\le F^2\). For \(b,o\in\{-1,1\}\) the marginal state probabilities are \(m_i(b,o)=(1+oe_i+bof_i)/4\).

Put \(k=3\theta/2=99/100\) and apply (10) to each common state.
\begin{equation*}
\begin{aligned}
u
&\le \sum_{b,o}\left(\prod_i m_i(b,o)\right)^\theta\\
&\le \tfrac13\sum_i\sum_{b,o}\bigl(m_i(b,o)m_{i+1}(b,o)\bigr)^k\\
&\le 4^{1-2k}(1+e_\times+f_\times)^k\\
&\le 4^{1-2k}\bigl(1+k(e_\times+f_\times)\bigr).
\end{aligned}
\end{equation*}

AM--GM gives the second line. The third uses \(\sum_{b,o}m_i(b,o)m_{i+1}(b,o)=(1+e_i e_{i+1}+f_i f_{i+1})/4\) in Jensen's inequality, and the last uses the tangent at one.

Set \(\gamma=4^{2-2k}=2^{1/25}\) and \(\beta=k\gamma/3\). Substituting into \(D=(4u-1)/3-e_\times\) gives

\begin{equation*}
D\le (\gamma-1)/3-(1-\beta)e_\times+\beta f_\times
  \le 1/75+(1-V)/2+rF^2.
\end{equation*}

Here \(\gamma<26/25\) by the binomial theorem and \(0<\beta<r<1\). The covariance constraint and \(0<C\le r/2\) now give
\begin{equation*}
\frac{(1-r/2)^2}{2}\le r^2(V-F^2)+2CD
\le r^2+\frac{r}{75},
\end{equation*}

where the last step uses \(C\le r/2<r^2\) and \(2Cr\le r^2\) on the terms in \(1-V\) and \(F^2\). At \(r=17/33\) the left end exceeds the right by \(81/24200\), a contradiction. Uniform weights give the grid bounds.

\subsection{The six-interval bound}

Use \(d=d_{\rm up}\) and six intervals in Section 3.1, with the symmetric masses \(w\) in Appendix A.1. A violation gives a law for \(T=(T_1,T_2,T_3)\) supported on the admissible triples \(\mathcal A\). As in the median proof, variances and joint events constrain the same law. Here each constraint gives a score on state triples with nonpositive expectation. The certificate adds these scores with nonnegative coefficients to obtain a function \(\Phi\) for which
\begin{equation*}
\mathbb E\Phi(T)\le 0,
\qquad
\min_{t\in\mathcal A}\Phi(t)>0.
\end{equation*}
The first sign follows from the two inequalities (10) and (11). The second requires a finite check of the score at the possible triples. Together they exclude every law on \(\mathcal A\) satisfying the constraints.

\textbf{Quadratic scores.} The variance inequality compares the mean of a quadratic score with the score evaluated at the means. Writing \(a_i=\mathbb E f_i\), we have

\begin{equation*}
\mathbb E\!\left[2\sum_i f_if_{i+1}-r\sum_i f_i^2\right]
\le 2\sum_i a_i a_{i+1}-r\sum_i a_i^2.
\end{equation*}

The interval law \(w\) lets us center functions of the interval labels exactly. Adding a nonnegative path function to one centered function and subtracting one from another makes the three means nonnegative, nonpositive, and zero. The right side is then nonpositive. For a stronger test, the certificate combines many scalar scores using a Gram matrix. Its other matrix check makes the score nonpositive at every mean vector consistent with the centered interval functions. Appendix A.1 gives both checks.

\textbf{Event scores.} Suppose \(E_i\) is an event on \(T_i\) and \(\mathbb P(E_i)\le\omega_i\), with given \(\omega_i>0\). Write \(x_i=\mathbb P(E_i)/\omega_i\). Inequality (10) bounds the probability of the intersection by \((\omega_1\omega_2\omega_3)^\theta(x_1x_2x_3)^\theta\). For distinct indices \(i,j\) and any \(\tau>0\),

\begin{equation*}
(x_1x_2x_3)^\theta
\le x_i^\theta x_j^{1-\theta}
\le\theta\tau^{\theta-1}x_i+(1-\theta)\tau^\theta x_j. \tag{12}
\end{equation*}

The first step uses \(x_l\in[0,1]\) and \(\theta\ge1/2\), and the second is weighted AM--GM. Thus we can reward the joint event by one and subtract a weighted cost for each of the two individual events in (12). The expected reward is at most the expected cost.

For example, choose an interval set \(D_i\) on each axis. Let \(E_i\) require \(b_i\in D_i\) and that \(P_i\) visit \(D_{i+1}\times D_{i+2}\). Its probability is at most \(w(D_i)\). On an admissible triple the three local events occur together exactly when all three labels lie in their chosen sets. The reward detects membership in a box of the coarse grid, and the individual costs also sense where each path goes. Other tests restrict two paths directly and retain the interval condition on the third axis.

\textbf{Checking the sign on triples.} Permuting coordinates or reversing all orders preserves admissibility, the interval law and the two inequalities. The certificate sums the transformed tests with nonnegative coefficients and adds centered interval functions, which have mean zero. Appendix A reconstructs \(\Phi\) and verifies a rounded-down minimum of \(861\cdot10^{-14}\) over \(\mathcal A\). This gives the second sign and proves (2). Uniform weights give the rectangular bound. Equations (1), (8) and (9) give the bound for every coarse law.

\section{The lower bound}

To count grid points at every \(n\), we seek leaves with side masses within fixed factors of \(1/n\). We stop three words at about a third of the desired logarithmic scale and cycle their axis roles to balance the sides.

\subsection{A finite packing with ordered insertions}

The packing starts with a template and places copies within selected parents, as in Lemma 3. Its additional products use symbols inserted at cuts in the coordinate orders. A pair can obstruct comparability only if the products can share a coordinate symbol. When collapsing the new symbols back to the old order preserves strict separation in the other two axes, that pair still compares. Appendix B.1 checks the remaining pairs in the refined order and assigns masses to the symbols.

The resulting \(4{,}757{,}344\) products have volumes \(V_e\). Appendix B.2 checks the power sum \(Q(s)\) on either side of its root and uses a derivative bound to enclose the critical exponent.
\begin{equation*}
1.56004835494<d_*<1.560048354944. \tag{13}
\end{equation*}

Lemma 3 gives \(\rho_3\ge d_*\). Since \(Q(d_*)=1\), the weights \(p_e=V_e^{d_*/3}\) serve as probabilities. A leaf with total mean logarithmic shrinkage \(T\) then has probability \(e^{-d_*T}\), so a lower bound on mass near a specified scale also counts leaves there.

\subsection{Stopping near the target scale}

Write \(d=d_*\) and draw each successive label independently with probability \(p_e\). For one draw let \(\ell_i=-\log a_{ie}\), let \(s=(\ell_1+\ell_2+\ell_3)/3\), and put \(y_i=\ell_i-s\). Thus \(s\) controls the scale of the box and the \(y_i\) describe its shape. The increment bound certified in Appendix B.2 is
\begin{equation*}
h=27/16,\qquad 2h<s<31. \tag{14}
\end{equation*}

Let \(L_i\) be the accumulated logarithmic shrinkage, \(S\) its mean over the three axes, and \(Z_i=L_i-S\). Before each draw, assign the coordinate role with the smallest mean deviation \(\mathbb E y_i\) to the most shrunken axis, and continue in opposite order. This choice applies to every child of that node. The scalar increments of \(S\) remain independent with law \(s\), since a permutation preserves their value.

Put \(t=(\log n)/3\ge72\) and stop at the first \(\sigma\) with \(S_\sigma\ge t-72\). By (14) this is a bounded stop and leaves a gap \(q=t-S_\sigma\) in \([41,72]\). The exponential weights \(e^{\lambda Z_i}\) emphasize the axes receiving the strongest correction. The supermartingale in Appendix B.3 gives
\begin{equation*}
\mathbb E e^{\lambda\max_i Z_{\sigma,i}}\le 14 e^{31\beta}. \tag{15}
\end{equation*}
The constants \(\lambda,\beta\) in Appendix B.3 are independent of the target \(t\).

Beyond \(\sigma\), select words whose \(S\) lands in \([t-h,t+h]\). Every scalar increment exceeds the window width \(2h\), so each branch hits it at most once. The selected words therefore form a prefix-free family. With \(\nu=25/16\), give a hit an extra weight \(e^{-\nu|S-t|}\) to account for the remaining scale error. If \(T_k\) is the sum of the first \(k\) scalar increments after \(\sigma\), Appendix B.4 checks
\begin{equation*}
\inf_{41\le q\le72}
\mathbb E\sum_{k\ge1}\mathbf1_{\lvert T_k-q\rvert\le h}
                          e^{-\nu\lvert T_k-q\rvert}\ge\delta. \tag{16}
\end{equation*}
The future scalar increments have their fixed law after any history at \(\sigma\). Thus \(\delta>0\) lower-bounds the weighted probability of a hit for every remaining gap.

\subsection{Balancing three stopped words}

Group the stopped words by their final \((Z_1,Z_2)\) in squares of side \(w_0=2\). The square indexed by \((i,j)\in\mathbb Z^2\) has representative \((w_0i,w_0j,-w_0(i+j))\) in the plane \(\sum_i Z_i=0\). Concatenate three words from one square with the three cyclic permutations of their coordinate roles. The three cyclic shifts of the representative sum to zero. Each residual has the form \((a,b,-a-b)\) with \(a,b\in[0,w_0)\), so after cycling, each coordinate of the sum has absolute value at most \(2w_0\). In a zero-sum triple the sum of the positive parts equals the largest absolute value, hence the accumulated deviations have positive-part sum at most \(2w_0\). Prefix-freeness gives a unique split into the three words, so their concatenations give an admissible family as in Section 2.

Let \(g_{ij}\) be the mass of the square after weighting the words as in (16). Three independent words in the same square contribute \(g_{ij}^3\). Give each square a weight \(F_{ij}\in[0,1]\) that decreases with the largest coordinate of its representative and vanishes outside a finite region. Appendix B.4 uses (15) to control the spread of the squares and (16) to bound their weighted mass, giving \(\sum g_{ij}F_{ij}\ge W>0\). With \(D=\sum F_{ij}^{3/2}\), Hölder's inequality gives
\begin{equation*}
\sum_{i,j} g_{ij}^3\ge W^3/D^2. \tag{17}
\end{equation*}
For an indicator of a set of squares, this bound is the cube of their mass divided by the square of their number. The varying weights give more credit to squares with smaller deviations.

Set \(x=\log n\). A leaf with mean shrinkage \(T=S_1+S_2+S_3\) has probability \(e^{-dT}\) under the word law. Sampling \(n\) independent uniform coordinates per axis hits it with probability at least \((1-e^{-1})^3 e^{-\sum_i(L_i-x)_+}\), by \(1-(1-a)^n\ge(1-e^{-1})\min\{na,1\}\) for \(a\in[0,1]\). The positive-part bound on the deviations and \(\nu>\max\{d,3-d\}\) give
\begin{equation*}
\begin{aligned}
d(T-x)-\sum_i(L_i-x)_+
&\ge d(T-x)-3(T-x)_+-2w_0\\
&\ge -\nu\sum_{j=1}^3|S_j-t|-2w_0.
\end{aligned}
\end{equation*}

Summing the hit probabilities and ranking the samples gives, by (17) and \((1-e^{-1})^3>1/4\),

\begin{equation*}
G(n)\ge n^d e^{-2w_0}W^3/(4D^2).
\end{equation*}

Appendix B.4 verifies \(e^{42-2w_0}W^3>4D^2\). For \(\log n<216\), take \(k=\lfloor\sqrt n\rfloor\) and the \(k^3\) triples \((ka+b,kb+c,kc+a)\) with \(0\le a,b,c<k\), translated by \((1,1,1)\). Fixing one coordinate fixes two digits, and the other two coordinates increase with the free digit. Hence \(G(n)\ge k^3\ge n^{3/2}/8\). Since \(216(d-3/2)+\log8<42\), this is at least \(e^{-42}n^d\) in the remaining range. This proves (3).

\section{Consequence for color-avoiding paths}

For a three-colored tournament let the length of a path count its vertices. Let \(g(m)\) be the largest length guaranteed for a path avoiding some color in an arbitrary \(m\)-vertex tournament. The finite comparison in [4] implies that the limit of \(\log g(m)/\log m\) is \(1/\rho_3\). The new bounds give

\begin{equation*}
\frac{200000000}{377177277}
\le\lim_{m\to\infty}\frac{\log g(m)}{\log m}
<\frac{1}{1.56004835494}. \tag{18}
\end{equation*}

A concrete target is \(\rho_3\le5/3\). By (1) this is equivalent to \(\mathcal I_q(P)\ge (9/5)H(B)\) for every finite law. A law with smaller section cost would give, through the chain construction, a packing of exponent greater than \(5/3\).

\appendix
\section{The finite upper certificate}

\subsection{Reconstructing the score}

The interval masses for Section 3.3 are
\begin{equation*}
w=\frac1{100000}(16693,16652,16655,16655,16652,16693).
\end{equation*}
Number the \(6\binom{10}{5}=1512\) states by \(252b+j\), where \(b\) is the interval and \(j\) is the lexicographic index of the five first-coordinate steps. The inputs give rational features, two integer matrices with a common scale, event tests, and interval functions. The verifier applies the stored feature-table updates before evaluating the scores.

Let \(z_i=z(T_i)\in\mathbb R^{22}\) be the feature vector, with its first five entries depending only on \(b_i\) and centered under \(w\). Form the block matrix \(\mathcal M\) with diagonal blocks \(A\), forward cyclic blocks \(B\), and reverse blocks \(B^\top\). Its positive definiteness permits the factorization \(\mathcal M=C^\top C\). For each row of \(C\) apply the scalar variance test of Section 3.3 to the three block contributions. The sum is the score
\begin{equation*}
\mathcal Q(z_1,z_2,z_3)=\sum_i\bigl(2z_i^\top B z_{i+1}-r z_i^\top A z_i\bigr).
\end{equation*}
Its expectation is bounded by \(\mathcal Q(\mathbb E z_1,\mathbb E z_2,\mathbb E z_3)\). The first five entries of each mean vanish. The verifier checks positive definiteness of the \(66\times66\) matrix \(\mathcal M\) and the scaled \(51\times51\) matrix for \(-\mathcal Q\) restricted to the remaining entries. Fraction-free elimination gives the leading principal minors.

The six signed quadratic tests use \(f_1=A_1(b_1)+U(T_1)\), \(f_2=A_2(b_2)-V(T_2)\), and \(f_3=A_3(b_3)\). Their coefficient tables give integer values in units of \(1/64\) before centering the \(A_i\). The verifier checks \(U,V\ge0\), so the mean score is nonpositive by the scalar test.

The interval-box test and the two path-pair tests specify interval subsets, indices \(i,j\), slopes \(\tau=2^{k/64}\), and multipliers. The latter tests also specify path subsets for \(E_1,E_2\) and use their two probabilities in (12). With \(\Omega=(\omega_1\omega_2\omega_3)^\theta\), (12) gives a nonpositive expectation for
\begin{equation*}
\mathbf1_{E_1\cap E_2\cap E_3}
-\Omega\left(
 \theta\tau^{\theta-1}\frac{\mathbf1_{E_i}}{\omega_i}
 +(1-\theta)\tau^\theta\frac{\mathbf1_{E_j}}{\omega_j}\right).
\end{equation*}
The verifier checks that all multipliers are nonnegative and subtracts the \(w\)-means of the added interval functions.

The implementation adds cyclic rotations and uses order reversal and exchange of the other two axes to complete the symmetrization. This stores the score as three ordered-pair terms and three terms indexed by a state and the other two intervals. For a base in \((0,1)\), rounding an exponent up lowers the power and rounding it down raises the power. The checker uses a binary exponent and outward-rounded integer square roots and products. It rounds rewards down and costs up so that each stored integer is a lower bound in units of \(10^{-14}\).

\subsection{Exhaustion of the path triples}

The number of paths through a cell \((b,c)\) is

\begin{equation*}
N(b,c)=\binom{b+c}{b}\binom{10-b-c}{5-b}.
\end{equation*}

For fixed interval labels \((a,b,c)\) there are \(N(b,c)N(c,a)N(a,b)\) choices of paths. Summing over the \(6^3\) label triples gives \(139{,}207{,}960\) admissible triples. The Python enumeration and the C++ traversal, which constructs its own path lists, both give a minimum of \(861\) in the stored units. Bounds on the entries ensure their six-term sums fit in signed 64-bit integers.

\section{The finite lower certificate}

\subsection{From the template to the final masses}

The construction replaces \(1{,}125\) of the \(4{,}224\) template products by copies of the template. It then adds \(900\) products using a new symbol, \(392\) using two existing distinguished symbols, and \(953\) using an existing symbol or interval on each of two axes. The total is \(4224+1125(4224-1)+900+392+953=4{,}757{,}344\).

At the template level, the verifier checks the common-symbol and strict-separation conditions from Section 2 using integer endpoints and incidence sets. A refined parent stores a permutation of the axes and a choice of simultaneous order reversal. Its child runs are obtained by cutting the ordered parent side at the template's relative endpoints. For an interval \([l,h)\) to be tested against such a parent, its image in that parent's order is the interval of ranks \([o(l),o(h))\), where \(o(t)\) counts ordinary cells of the parent below \(t\). This determines all children that might meet it, with the rank interval reversed when the parent uses reversed order.

Ordinary parent pairs inherit comparison from the template. For products modified by insertion or enlargement, the checker either inherits comparison by collapsing the inserted symbols monotonically, or finds the relevant incidences in the parent and child ranks and checks the affected pairs in the actual order, including the distinguished symbols. To test two newly added products, an ordinary run can meet only an overlapping run, and a distinguished symbol can meet only another occurrence of that symbol. This generates every pair which can tie in some coordinate. The checked two-axis strict separations settle these pairs. For some added products the verifier tests all pairs directly.

The rational weights reweight \(20{,}000\) runs of constant product membership on each axis and adjust \(2{,}245\) distinguished symbols. A run's mass change is determined by its endpoints, previous masses, and incident products. The verifier checks the containment and positivity needed to use the whole change for each incident side. It separately updates the distinguished symbols and their incident sides. Dividing by the axis totals gives the rational \(a_{ie}\) used in Section 4.

\subsection{Pressure and logarithmic moments}

For each product, the verifier encloses \(V_e^{s/3}\) at \(L_0=1.560048354935\) and \(U_0=1.560048354947\). It evaluates the fractional powers by a dyadic rescaling followed by chord and tangent bounds for the concave power on each tabulated interval. Powers at the tabulated rational endpoints are bounded by successive square roots with integer rounding in units of \(10^{-66}\). Summing the lower bounds at \(L_0\) and the upper bounds at \(U_0\) gives \(Q(L_0)-1>4.10\times10^{-11}\) and \(1-Q(U_0)>2.52\times10^{-11}\).

The log table uses the positive series \(-\log x=2\sum_{j\ge0}z^{2j+1}/(2j+1)\), with \(z=(1-x)/(1+x)\) after rescaling to \(1/2\le x\le1\). Bounding the tail by a geometric series encloses each log. The width of the root bracket and \(s_e=-\log(V_e)/3<31\) allow the pressure term bounds at \(L_0,U_0\) to be converted into bounds on \(p_e\) by factors \(1-10^{-6}\) and \(1+10^{-6}\), respectively. These intervals give (14) and the logarithmic moment bounds in Appendix B.3.

Let \(E\) be the certified positive lower bound on \(Q(L_0)-1\) and \(F\) the certified positive lower bound on \(1-Q(U_0)\). For \(Q'(x)=-\sum_e s_e e^{-x s_e}\), the bound \(\mathbb E s<8.15\) gives \(-Q'(d_*)<8.15\). For \(L_0\le x\le d_*\) one has \(-Q'(x)\le 8.15/(1-31(U_0-L_0))\) by \(s_e<31\) and \(e^v\le(1-v)^{-1}\) for \(0\le v<1\). For \(d_*\le x\le U_0\), the derivative magnitude is at most \(8.15\). Hence

\begin{equation*}
L_0+\frac{E(1-31(U_0-L_0))}{8.15}
\le d_*\le U_0-\frac{F}{8.15}.
\end{equation*}

The exact rational endpoints here imply (13).

\subsection{Controlling the side lengths}

Use the increment variables \(s,y_i\) and the accumulated variables \(S,Z_i\) from Section 4.2. With \(m_i=\mathbb E y_i\), the moment enclosures of Appendix B.2 give
\begin{equation*}
\begin{gathered}
8.13<\mathbb E s<8.15,\qquad \max_i\mathbb E y_i^2<0.649,\\
\min_i m_i<-0.002129,\qquad \max_i m_i>0.002335 .
\end{gathered}
\end{equation*}

Let \(\lambda=3/1250\), \(\beta=76/10^9\), \(J=\sum_i e^{\lambda Z_i}\), and \(b=\mathbb E(e^{\beta s}-1)\). Since \(|y_i|\le2s<62\), the quadratic remainder for the exponential and the \(L^2\) triangle inequality give
\begin{equation*}
\begin{aligned}
u_i&=\mathbb E(e^{\lambda y_i+\beta s}-1)\le\lambda m_i+c,\\
c&=8.15\beta+\tfrac12 e^{62\lambda+31\beta}(0.806\lambda+31\beta)^2.
\end{aligned}
\end{equation*}
The rational checks give \(c<0.002129\lambda\), \(2c<0.002335\lambda\), and \(3c<14(8.13)\beta<14b\). The first two partial sums of the increasing sequence \(\lambda m_i+c\) are negative, since \(\sum_i m_i=0\), and its total is \(3c\). The adaptive axis permutation pairs that sequence with the decreasing weights \(e^{\lambda Z_i}\). Summation by parts bounds the sum of their products by \(3c\) times the smallest weight, which is at most one because \(\sum_i Z_i=0\). If \(\pi(i)\) is the role assigned to axis \(i\), the conditional expected increment of \(e^{\beta S}(J-14)\) is therefore
\begin{equation*}
e^{\beta S}\left(\sum_i e^{\lambda Z_i}u_{\pi(i)}-14b\right)\le0.
\end{equation*}
Optional stopping at the bounded \(\sigma\) gives \(\mathbb E(e^{\beta S_\sigma}(J_\sigma-14))\le-11\). Since \(t-72\le S_\sigma<t-41\), we get \(\mathbb E J_\sigma\le14e^{31\beta}\). This proves (15).

\subsection{The renewal and sampling constants}

To verify (16), put \(B=256\) and assign each increment \(s_e\) to a certified range \([j_e/B,(j_e+2)/B]\). Add a rounded-down lower bound on \(p_e\) to the entry at \(j_e\). The resulting table is in units of \(10^{-14}\) and has total mass at most one. Its \(k\)-fold convolution, rounded downward at each step, lower-bounds the probabilities of the index sum \(J\). Such an index sum implies that the actual increment lies in \([J/B,(J+2k)/B]\).

For \(u=\lceil Bq\rceil\), \(1\le j\le27\), and \(b=Bj/16\), each index sum satisfying \(u-b\le J<u+b-2k\) forces \(|T_k-q|\le j/16\). Add its mass to the corresponding event bound. Use weights \(z^j-z^{j+1}\) for \(j<27\) and \(z^{27}\) for the last event, with \(z=9069/10000<e^{-25/256}\). On each path the combined weight of the counted events is at most \(e^{-\nu|T_k-q|}\) inside the window. Only \(k\le\lfloor(72+h)/(2h)\rfloor\) can contribute. The convolution is performed as an integer polynomial product with enough bits per coefficient to avoid carries. Taking the minimum for every integer \(u\) from \(41B\) through \(72B\) gives a uniform \(\delta>0.11773678\).

For (17), let \(H_{ij}\) be the largest coordinate of the representative of a square and choose \(R=1776\). The square weights and the lower bound on their mass are
\begin{equation*}
\begin{aligned}
F_{ij}&=\bigl(1-e^{\lambda(H_{ij}-R)}\bigr)_+,\\
W&=\delta\bigl(1-14e^{31\beta+\lambda(2(72+h)+2w_0-R)}\bigr).
\end{aligned}
\end{equation*}
The post-\(\sigma\) scalar increment of a selected continuation is at most \(72+h\). Since \(|y_i|\le2s\), its square has \(H_{ij}\le\max_i Z_{\sigma,i}+2(72+h)+2w_0\). Substitute this upper bound in \(F_{ij}\) to obtain a lower bound common to all selected continuations of the history at \(\sigma\). Multiply by \(\delta\) from (16), average over histories, and drop the positive part. Now (15) gives \(\sum g_{ij}F_{ij}\ge W\).

To bound \(D\), the number of squares with \(H_{ij}=w_0a\) is \(9a\) for \(a\ge1\) and one for \(a=0\). Indeed \(H_{ij}\le w_0a\) is equivalent to \(i,j\le a\) and \(i+j\ge-a\), giving \((3a+1)(3a+2)/2\) integer pairs. Use \(F_{ij}^{3/2}\le(F_{ij}+F_{ij}^2)/2\) to bound \(D\) shell by shell. Taylor bounds and rational arithmetic certify the drift inequalities of Appendix B.3, \(W>0\), and \(e^{42-2w_0}W^3>4D^2\).

\subsection{Reproduction}

The \href{https://github.com/aomussi/ai-math-open-problems/blob/2bbec0117e3bb8311129282209a2280dc6757155/results/green-problem-88/quantitative-bounds/certificates/README.md}{verification guide} gives the dependencies, commands, checksums, and output records for both bounds. The \href{https://github.com/aomussi/ai-math-open-problems/tree/2bbec0117e3bb8311129282209a2280dc6757155/results/green-problem-88/quantitative-bounds/certificates}{verification code and certificates} are pinned to the same commit.

\section*{AI disclosure}

Shuma Sato set the research direction and directed preparation of the materials. AI systems generated the mathematical arguments and verification code and assisted with the computations, drafting, and revision.

\section*{References}

[1] J. Fox, B. Sudakov, and Y. Wigderson. \emph{Color-avoiding directed paths in tournaments}. \href{https://arxiv.org/abs/2512.10438v2}{arXiv:2512.10438v2}.

[2] W. T. Gowers and J. Long. \emph{The length of an \(s\)-increasing sequence of \(r\)-tuples}. Combinatorics, Probability and Computing \textbf{30} (2021), 686--721. \href{https://doi.org/10.1017/S0963548320000371}{DOI}. Section and problem numbers follow \href{https://arxiv.org/abs/1609.08688v2}{arXiv:1609.08688v2}.

[3] B. Green. \emph{100 open problems}, Problem 88. \href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf\#page=42}{Author's problem list}.

[4] S. Sato. \emph{A Constant-Factor Comparison for 2-Comparable Sets of Triples and Color-Avoiding Paths in Three-Colored Tournaments}. \href{https://hexagonmath.org/2611.01237v4}{Hexagon preprint 2611.01237v4}, 2026.

[5] I. Csiszár, J. Körner, L. Lovász, K. Marton, and G. Simonyi. \emph{Entropy splitting for antiblocking corners and perfect graphs}. Combinatorica \textbf{10} (1990), 27--40. \href{https://doi.org/10.1007/BF02122693}{DOI}.

[6] R. P. Dilworth. \emph{A decomposition theorem for partially ordered sets}. Annals of Mathematics \textbf{51} (1950), 161--166. \href{https://doi.org/10.2307/1969503}{DOI}.

[7] E. A. Carlen and D. Cordero-Erausquin. \emph{Subadditivity of the entropy and its relation to Brascamp--Lieb type inequalities}. \href{https://arxiv.org/abs/0710.0870v2}{arXiv:0710.0870v2}.

[8] A. Tiskin. \emph{Packing tripods: Narrowing the density gap}. Discrete Mathematics \textbf{307} (2007), 1973--1981. \href{https://doi.org/10.1016/j.disc.2004.12.028}{DOI}.
\end{document}